\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Which discovery paths can e-BH produce?},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[False discoveries along a step-up path]{Which discovery paths can e-BH produce?}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\subjclass[2020]{Primary 62J15, 90C27}
\keywords{e-values, false discovery proportion, step-up testing, multiple testing, sharp probability bounds, post-selection, multiple levels}
\begin{document}
\begin{abstract}
We characterize the joint law of false and total discovery counts over all e-BH levels on one score vector. One inequality per null rank suffices, even for random jump times and heterogeneous mean bounds. A single permutation law independent of the path implements all null assignments. On finite grids a polynomial flow program optimizes path-dependent losses, including repeated threshold crossings.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & Price inequalities for the full joint law on a finite grid & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & Polynomial optimization of path-dependent reporting rules & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:E]{Theorem E} & Continuous levels with one independent random permutation & \hyperref[pf:E]{p.~\pageref*{pf:E}}\\
\hyperref[thm:A]{Theorem A} & An attainable region with one inequality per null rank & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & Sharp exceedance by a program in the false count & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
How often can the false discovery proportion cross a threshold? A large budget on one null cannot always help. That null enters a rejection set only once. At several levels, a rejected null must also be paid for when it first enters, even if the final threshold is much lower.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \x/\b in {1/2.4,2/2,3/1.45,4/1,5/.6}{
 \fill[sea!18] (\x-.33,0) rectangle (\x+.33,\b);
 \draw[cool] (\x-.33,\b)--(\x+.33,\b);
 \node[below] at (\x,0){$b_{\x}$};}
\draw[hot,dashed](2.5,-.18)--(2.5,2.55);
\draw[decorate,decoration={brace,amplitude=4pt},rust] (2.8,1.75)--(5.28,1.75) node[midway,above=6pt]{$B_2$};
\node[tag] (e) at (8,1.65){$V=4,\ R=r$};
\draw[flow] (e.south west) to[bend left] node[below=3pt]{$\ge 2t_r$} (5.05,.35);
\node at (1.5,2.85){at most two};
\end{tikzpicture}
\caption{Cut after the two largest budgets. With threshold $t_r$ at rank $r$, a four-null rejection must charge at least two scores to the remaining three budgets. Sharing those budgets across all counts gives the whole region.}\label{fig:key}
\end{figure}
\endgroup
\section{From scores to a transport problem}
There are $h$ null scores with expectation bounds $b_1\ge\cdots\ge b_h\ge0$ and $a$ other scores, all nonnegative. Let $t_1\ge\cdots\ge t_{h+a}>0$. Choose the largest $r$ with at least $r$ scores at least $t_r$, taking zero if none, and reject the top $r$. Write $R=r$ and let $V$ count rejected true nulls. For e-BH \cite{w}, $t_r=(h+a)/(\alpha r)$. Fixed weights on null e-values give the budgets.

Set $B_k=\sum_{i>k}b_i$. Call $(v,r)$ admissible if $0\le v\le h$ and $0\le r-v\le a$, with both counts integral.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
A probability table $p_{vr}$ on admissible pairs is realizable if and only if
\[
 \sum_{v,r:\,r>0} t_r (v-k)_+ p_{vr}\le B_k,
 \qquad k=0,\dots,h-1 .
\]
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
Necessity follows by counting outside the first $k$ nulls as in Figure~\ref{fig:key}.

For sufficiency make one row for each positive mass with $v>0$, and put $c=p_{vr}t_r$ on that row. Send $vc$ units from it to null columns, at most $c$ along each edge. The column capacities are $b_i$. In a cut retaining $k$ columns on the source side, the least contribution from each row is $\min(vc,(h-k)c)$. Thus the needed inequalities are
\[
 \sum c(v-h+k)_+\le \sum_{i\in J} b_i,\qquad |J|=k .
\]
The cheapest $k$ columns are the last $k$. The hypotheses give these cuts, so max-flow min-cut \cite{f} gives the allocation.

Divide the row by $c$. The entries lie in $[0,1]$ and sum to $v$. They are inclusion probabilities of a random $v$-set, since any fractional vertex would have two fractional coordinates admitting opposite perturbations. On the row give precisely those nulls and $r-v$ alternatives score $t_r$, with every other score zero. Use the same prescription on rows with $v=0$ and all zero scores for $r=0$. No larger rank can qualify. Column loads are precisely the null expectations.
\end{proof}

\section{Choosing the false count}
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
For $0<q\le1$ put $r_v=\min(a+v,\lfloor v/q\rfloor)$ for $1\le v\le h$. The supremum of $\Pr(V/\max(R,1)\ge q)$ is the maximum of $\sum_v x_v$ for $x_v\ge0$, $\sum_v x_v\le1$, subject to
\[
 \sum_{v=1}^h t_{r_v}(v-k)_+x_v\le B_k \qquad(0\le k<h).
\]
For any count loss $L(v,r)$, its worst expectation is the minimum of $z+\sum_k y_kB_k$ over $y_k\ge0$, $z\in\R$ with
\[
 L(v,r)\le z+t_r\sum_k y_k(v-k)_+
\]
on all admissible pairs, using zero for the last term at rank zero.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
Transfer each successful row to $(v,r_v)$. This preserves success and weakly decreases all charges. Transfer the other rows to $(0,0)$ and apply Theorem A in both directions. The second assertion is finite linear programming duality applied before the transfers.
\end{proof}

For $h=2$, $a=1$, $q=2/3$ and $t_r=6/r$, the two charges at $k=0$ are $6,4$. With budgets $(1,0)$ only $v=1$ can occur on success, giving $1/6$. Budgets $(1/2,1/2)$ allow $v=2$ with probability $1/4$.\begin{corollary}\label{cor:extra}
With equal budgets $b_i=b$ and at least one null, the sharp probability in Theorem B is
$\min(1,hb/\min_{v\ge1} v t_{r_v})$, where the minimum is over $v\le h$.
\end{corollary}
\begin{proof}\phantomsection\label{pf:cor:extra}
The total budget gives the upper bound. On success use a minimizing count and choose its null subset uniformly. Equal expected loads make every budget feasible.
\end{proof}

For e-BH the effective threshold in this formula is the least \emph{attainable} false discovery proportion at or above $q$. Indeed $v t_{r_v}=(h+a)v/(\alpha r_v)$. Thus the discrete correction to the Markov bound depends on the number of alternatives even under unrestricted dependence.

\section{Several levels on the same observations}
Use the same scores at levels $j=1,\ldots,m$. Write $t_{jr}$ for the positive threshold at level $j$ and rank $r$. Assume thresholds are nonincreasing in rank and strictly decreasing in level at each rank. This includes e-BH at any strictly increasing grid of nominal levels.

A path $P=((v_j,r_j))_{j=1}^m$ has admissible counts and starts at $(v_0,r_0)=(0,0)$. Call it nested if both $v_j$ and $r_j-v_j$ are nondecreasing. The first $v_j$ positions of the ordered null list have entered by time $j$. Charge each new null the price $t_{j,r_j}$ at entry and every unused null zero. Write $c(P)$ for these $h$ prices in entry order. They are already decreasing in the weak sense.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
A probability distribution on count paths is attainable if and only if it is supported on nested paths and
\[
 \E\sum_{j:r_j>0} t_{j,r_j}
  \left[(v_j-k)_+-(v_{j-1}-k)_+\right] \le B_k,
 \qquad k=0,\dots,h-1 .
\]
In particular a target for several moments of this path can be tested by imposing it on a common path law.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
Use a common tie order. Rejection sets are nested since every qualifying rank stays qualified. On each path, even after excluding the $k$ largest budgets the remaining nulls must pay at least the $h-k$ smallest prices. That sum is precisely the random quantity on the left.

To realize one path without regard to budgets, give every entrant, including each alternative, its entry price, and all never-rejected hypotheses zero. At level $j$ the first $r_j$ qualify when $r_j>0$. At rank $s>r_j$ the item either never enters or first enters at some $i>j$ with $r_i\ge s$. In the latter case its score satisfies
\[
 t_{i,r_i}\le t_{i,s}<t_{j,s}.
\]
Thus later assignments create no earlier overshoot.

It remains to match identities across paths. The possible vectors of expected null charges from this construction form
\[
 K=\sum_P \Pr(P)\operatorname{conv}\{\sigma c(P):\sigma\text{ a permutation}\}.
\]
We need $b\in K+\R_+^h$. Otherwise separation from this closed convex set yields a nonnegative vector $y$ with $y^Tb<\min_{z\in K}y^Tz$. List the coordinates of $y$ in increasing order. By rearrangement $y^Tb$ is at least their scalar product with the decreasing budget list. The minimum on $K$ pairs this same increasing list with $\E c(P)$. Every increasing nonnegative list is a nonnegative combination of suffix indicators. The inequalities rule out separation. Conditional random permutations now realize the required law.
\end{proof}

\section{Adaptive reporting}
A data analyst may inspect the whole grid and present a level at which a violation occurs. Summing one-level probability bounds ignores that later rejections must contain earlier ones.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
For any sets $H_j$ of admissible count pairs the largest probability of a visit to some $H_j$ is the value of a linear program with $O(m(h+1)^2(a+1)^2)$ variables and a polynomial number of constraints. It admits an extremizing score law. The same holds for arbitrary additive transition rewards, or rewards monitored by a finite state machine with a corresponding state factor.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
Use a layered graph on states $(v,r-v)$, with edges for coordinatewise increases including equality. Attach a bit recording whether a visit has occurred, updated by the arriving state. Start one unit at the origin with bit zero. Require nonnegative flows with conservation and free terminal distribution. Give each edge the $h$ costs from Theorem C for that transition, with zero cost at $r=0$. Bound each total cost by the corresponding $B_k$ and maximize terminal flow with bit one.

A distribution on paths gives these flows. Conversely follow positive edges to a terminal, remove the smallest flow on that path and repeat. The resulting distribution obeys all the cost inequalities and has the reported objective. Apply Theorem C. Deterministic state updates and linear edge rewards work by the same decomposition.
\end{proof}

For example with no alternatives and thresholds $t_{jr}=h/(\alpha_jr)$, every positive count has false fraction one. A visit at any level then reduces to a positive count at the final level. With alternatives, a later entry can instead remove a violation, and the bit retains it.
\section{The entire e-BH curve}
Take the thresholds $N/(\alpha r)$ with $N=h+a$, $0<\alpha\le1$, and counts zero at level zero. All scores are finite and nonnegative. A candidate random path has nondecreasing integer null and alternative counts $V(\alpha)$ and $R(\alpha)-V(\alpha)$, bounded by $h,a$, with right-continuous paths starting at zero. The jump times need not lie on a fixed grid.

For the $i$th null entry let $\tau_i$ be its first rejection level in the ordered null list. This means the first level with $V(\alpha)\ge i$, without assigning a null identity. Put
\[
 c_i=\frac{N}{\tau_i R(\tau_i)}
\]
when the entry exists and $c_i=0$ otherwise. All prices are measurable from the path. One may take the infimum over rational levels including one, and evaluate the right-continuous process by approximation from above.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:E}
A candidate law is generated by e-BH with the stated mean budgets if and only if
\[
 \sum_{i>k}\E c_i\le B_k,\qquad 0\le k<h .
\]
One random permutation of the null identities independent of the path suffices for realization. It may be drawn from a list of at most $h$ permutations for $h\ge1$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:E}
A finite score vector yields a right-continuous step path, since each rank becomes eligible at a closed threshold and there are only finitely many ranks. Counts of each type are nondecreasing. Entrants must pay at least the price at entry, and prices are ordered. Removing the $k$ largest budgets proves necessity.

Conversely give all entrants, null and alternative, the price at their first jump of entry. At any level $\alpha$ a rank $s>R(\alpha)$ with positive score enters at $\gamma>\alpha$. Its score is $N/(\gamma R(\gamma))<N/(\alpha s)$. The first $R(\alpha)$ scores qualify as a group if nonempty. Consequently the whole sample path is correct before any identities are assigned.

The vector $m=\E c$ is finite by the cut at zero and weakly decreasing. Apply the separating argument in Theorem C to the single polytope $\operatorname{conv}\{\sigma m\}$. Its suffix tests are just the displayed inequalities. Choose a convex combination dominated by $b$. Since the sum of coordinates is fixed, at most $h$ permutations are needed by affine dependence elimination. Draw independently from this combination and assign the realized prices in that order. The expected charges are the chosen combination of permutations of $m$. This construction handles all levels simultaneously. With no nulls the same entry rule for alternatives suffices.
\end{proof}

A single reported count can miss a binding constraint. With two true nulls, unit budgets and no alternatives, require one rejection at level $1/4$ and two at $1/2$. Considered separately the largest probabilities are $1/4$ and $1/2$. For the joint event the cheapest prices are $8,2$. Thus the largest probability is $1/5$. Use those scores in random order with probability $1/5$ and zeros otherwise. This event depends on two reports jointly. Selecting just one successful level on each outcome would lose the first entry price.

\Needspace{6\baselineskip}\section{Questions}
Which path laws can be realized when each null also has a prescribed one-dimensional distribution? For general continuously varying critical values without strict separation, what conditions on simultaneous jumps replace the entry-price construction?

\end{document}